\documentclass[11pt,letterpaper,reqno]{amsart}

\usepackage{amssymb}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathcal N}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Lp}[2]{\lVert #1\rVert_{L^{#2}}}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\mmpe}{mmpe}
\definecolor{curve}{HTML}{00665F}
\hypersetup{
  pdftitle={Single crossing in Gaussian estimation and a characterization of quadratic loss},
  pdfauthor={Yutong Zhang and Yaoran Yang},
  pdfkeywords={Gaussian channel, MMPE, MMSE, single crossing, convex loss}
}

\begin{document}

\title[Single crossing in Gaussian estimation]{Single crossing in Gaussian estimation and a characterization of quadratic loss}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu 610064, China}
\date{}

\begin{abstract}
Dytso et al.\ conjectured that if an input to an additive white
Gaussian noise channel matches the minimum mean $p$th error of an
isotropic Gaussian input at one signal-to-noise ratio, its error cannot
exceed the Gaussian error at any higher signal-to-noise ratio.
For $1\le p<\infty$, we prove that this comparison holds for all
inputs if and only if $p=2$. Equiprobable binary signaling violates
the comparison for $p=4$. Among finite coercive convex losses of
polynomial growth, the comparison at any one fixed pair of signal-to-noise
ratios characterizes positive definite quadratic losses up to translation
and an additive constant. For each $p\ne2$, the error curve of
a single input can cross a fixed Gaussian curve infinitely often near
zero signal-to-noise ratio. We determine the sharp lower
slope of the normalized reciprocal error. The optimal multiplicative
factor in the comparison is strictly less than two for each finite
$p\ge1$ and tends to $e^{1/e}$ as $p\to\infty$.
\end{abstract}

\maketitle

\section{The Gaussian comparison for the MMPE}\label{sec:channel}

In a scalar Gaussian channel, the minimum mean-square error (MMSE) of an
input can cross the MMSE of a Gaussian input only from above as the
signal-to-noise ratio (SNR) increases. This ordering lets
one bound the MMSE over a range of SNRs from its value at a single SNR,
a step used in the converse for the Gaussian broadcast channel
\cite{GWSSV}. Dytso et al.\ \cite{Dytso} asked whether the same ordering
holds for the minimum mean $p$th error (MMPE).

Consider the real $d$-dimensional additive white Gaussian noise (AWGN)
channel
\[
 Y_s=\sqrt{s}\,X+Z,\qquad Z\sim\N(0,I_d),\qquad Z\ \text{independent of }X.
\]
Here $s\ge0$ is the SNR parameter, $d\ge1$, and $\norm{\cdot}$ is the
Euclidean norm. For $1\le p<\infty$ set
\[
 R_p(X,s)=\inf_f\E\norm{X-f(Y_s)}^p,\qquad
 M_p(X,s)=R_p(X,s)^{2/p},
\]
where $f$ ranges over Borel estimators. In the normalization of
\cite[Definitions 1 and 2]{Dytso}, $R_p(X,s)=d\,\mmpe(X,s,p)$. Thus $M_p$ is
the square of the minimum $L^p$ error, and $M_2$ is the total MMSE.
For fixed $X,p,d$ write $M(s)=M_p(X,s)$ and
$G=G_{p,d}=(\E\norm Z^p)^{2/p}$.

For $X\sim\N(0,\beta I_d)$, the conditional mean minimizes the posterior
expected loss by symmetry and convexity. The posterior covariance is
$\beta I_d/(1+\beta s)$, so $M(s)=G\beta/(1+\beta s)$.
Dytso et al.\ conjectured that the factor $c_p$ in
\cite[Proposition 18, (54a), Remark 4]{Dytso} can be set to one for all
$p\ge1$. In our normalization, for $0\le s_0<s_1$ and $\beta\ge0$ this
is the implication
\begin{equation}\label{eq:conjecture}
 M(s_0)=\frac{G\beta}{1+\beta s_0}
 \quad\Longrightarrow\quad
 M(s_1)\le\frac{G\beta}{1+\beta s_1}.
\end{equation}
For a positive match the right-hand side is $G/(G/M(s_0)+s_1-s_0)$.
Thus the comparison asks whether
\[
 Q_p(X,s)=\frac{G}{M_p(X,s)}-s
\]
is nondecreasing. We write $Q_p(s)$ for a fixed input and set
$Q_p(s)=+\infty$ at zero risk. At $s=0$ we consider finite risks.

\subsection{A binary counterexample}
Let $d=1$, $p=4$, and let $X$ be uniform on $\{-1,1\}$, so $G=\sqrt3$.
Relative to standard Gaussian measure on the output space, the
unnormalized conditional risk at estimate $a$ is
\[
 \tfrac12 e^{-s/2}\big[e^t(1-a)^4+e^{-t}(1+a)^4\big],
 \qquad t=\sqrt{s}\,y .
\]
The stationarity equation $e^t(1-a)^3=e^{-t}(1+a)^3$ gives the unique
minimizer $a=\tanh(t/3)$, the binary phase-shift keying (BPSK) estimator
in \cite[(27a)]{Dytso}. Substitution gives
\[
 R_4(X,s)=e^{-s/2}\E\sech^3(\sqrt{s}Z/3).
\]
Since $\log\cosh u\le u^2/2$, Jensen's inequality yields
\[
 R_4(X,1)\ge e^{-1/2}\E e^{-Z^2/6}\ge e^{-2/3}.
\]
The risk formula gives $M(1/10)>0$, and the zero estimator gives
$M(1/10)\le1$. The matching variance at $s_0=1/10$ is therefore
$\beta=(G/M(1/10)-1/10)^{-1}>0$. At $s_1=1$ we have
\[
 \frac{\sqrt3}{\sqrt3/M(1/10)+9/10}
 \le\frac{\sqrt3}{\sqrt3+9/10}<\frac23<e^{-1/3}\le M(1).
\]
The strict inequalities follow from $\sqrt3<9/5$ and $e^{-x}>1-x$
for $x>0$. This contradicts \eqref{eq:conjecture}.
Figure~\ref{fig:binary} plots the error difference.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.33cm,y=19cm,every node/.style={font=\footnotesize}]
\foreach \t in {-0.08,-0.04,0,0.04,0.08}{
  \draw[black!16,line width=.4pt] (0,\t) -- (8,\t);
  \node[anchor=east] at (-.01,\t) {$\t$};}
\draw[black!65] (0,-.092) -- (0,.095);
\draw[black!65] (0,0) -- (8,0);
\foreach \x in {0,1,...,8}{
  \draw[black!65] (\x,0) -- (\x,-.0025);
  \node[anchor=north] at (\x,-.089) {$\x$};}
\node[anchor=north] at (8.39,-.089) {$s$};
\draw[curve,line width=1.15pt,line join=round] plot coordinates {
(0,-0.0246160) (0.05,-0.0116643) (0.1,0.0000000) (0.15,0.0104979) (0.2,0.0199372) (0.25,0.0284141) (0.3,0.0360147) (0.35,0.0428163)
(0.4,0.0488884) (0.45,0.0542935) (0.5,0.0590882) (0.55,0.0633237) (0.6,0.0670465) (0.65,0.0702987) (0.7,0.0731186) (0.75,0.0755414)
(0.8,0.0775989) (0.85,0.0793202) (0.9,0.0807322) (0.95,0.0818593) (1,0.0827241) (1.05,0.0833471) (1.1,0.0837475) (1.15,0.0839427)
(1.2,0.0839489) (1.25,0.0837809) (1.3,0.0834526) (1.35,0.0829767) (1.4,0.0823649) (1.45,0.0816282) (1.5,0.0807766) (1.55,0.0798196)
(1.6,0.0787659) (1.65,0.0776234) (1.7,0.0763998) (1.75,0.0751020) (1.8,0.0737365) (1.85,0.0723093) (1.9,0.0708260) (1.95,0.0692919)
(2,0.0677119) (2.05,0.0660905) (2.1,0.0644320) (2.15,0.0627402) (2.2,0.0610189) (2.25,0.0592716) (2.3,0.0575014) (2.35,0.0557113)
(2.4,0.0539041) (2.45,0.0520824) (2.5,0.0502487) (2.55,0.0484053) (2.6,0.0465541) (2.65,0.0446973) (2.7,0.0428367) (2.75,0.0409740)
(2.8,0.0391107) (2.85,0.0372484) (2.9,0.0353885) (2.95,0.0335323) (3,0.0316810) (3.05,0.0298357) (3.1,0.0279974) (3.15,0.0261672)
(3.2,0.0243459) (3.25,0.0225344) (3.3,0.0207334) (3.35,0.0189436) (3.4,0.0171658) (3.45,0.0154006) (3.5,0.0136484) (3.55,0.0119099)
(3.6,0.0101854) (3.65,0.0084755) (3.7,0.0067806) (3.75,0.0051009) (3.8,0.0034369) (3.85,0.0017889) (3.9,0.0001570) (3.95,-0.0014583)
(4,-0.0030570) (4.05,-0.0046389) (4.1,-0.0062036) (4.15,-0.0077512) (4.2,-0.0092814) (4.25,-0.0107942) (4.3,-0.0122895) (4.35,-0.0137672)
(4.4,-0.0152272) (4.45,-0.0166695) (4.5,-0.0180940) (4.55,-0.0195008) (4.6,-0.0208898) (4.65,-0.0222610) (4.7,-0.0236145) (4.75,-0.0249503)
(4.8,-0.0262684) (4.85,-0.0275688) (4.9,-0.0288517) (4.95,-0.0301170) (5,-0.0313649) (5.05,-0.0325955) (5.1,-0.0338087) (5.15,-0.0350047)
(5.2,-0.0361836) (5.25,-0.0373455) (5.3,-0.0384905) (5.35,-0.0396187) (5.4,-0.0407303) (5.45,-0.0418252) (5.5,-0.0429037) (5.55,-0.0439659)
(5.6,-0.0450118) (5.65,-0.0460417) (5.7,-0.0470557) (5.75,-0.0480539) (5.8,-0.0490364) (5.85,-0.0500033) (5.9,-0.0509549) (5.95,-0.0518912)
(6,-0.0528124) (6.05,-0.0537187) (6.1,-0.0546101) (6.15,-0.0554869) (6.2,-0.0563491) (6.25,-0.0571970) (6.3,-0.0580306) (6.35,-0.0588501)
(6.4,-0.0596558) (6.45,-0.0604476) (6.5,-0.0612258) (6.55,-0.0619905) (6.6,-0.0627418) (6.65,-0.0634800) (6.7,-0.0642051) (6.75,-0.0649173)
(6.8,-0.0656168) (6.85,-0.0663037) (6.9,-0.0669781) (6.95,-0.0676402) (7,-0.0682901) (7.05,-0.0689281) (7.1,-0.0695541) (7.15,-0.0701685)
(7.2,-0.0707712) (7.25,-0.0713625) (7.3,-0.0719425) (7.35,-0.0725113) (7.4,-0.0730691) (7.45,-0.0736160) (7.5,-0.0741521) (7.55,-0.0746777)
(7.6,-0.0751927) (7.65,-0.0756974) (7.7,-0.0761919) (7.75,-0.0766764) (7.8,-0.0771508) (7.85,-0.0776155) (7.9,-0.0780705) (7.95,-0.0785159)
(8,-0.0789518)};
\draw[curve,densely dashed] (1,0) -- (1,.0827241);
\fill[curve] (1,.0827241) circle[radius=1.8pt];
\draw[curve] (1,.0827241) -- (1.44,.098) -- (1.85,.098);
\node[anchor=west,text=curve] at (1.86,.098) {$\Delta(1)\simeq 0.08272$};
\fill (.1,0) circle[radius=1.65pt];
\draw[black!70] (.1,0) -- (.43,-.017) -- (.65,-.017);
\node[anchor=west] at (.66,-.017) {$s_0=0.1$};
\end{tikzpicture}
\caption{BPSK with $p=4$. The ordinate is
$\Delta(s)=M(s)-G\beta/(1+\beta s)$, with $\beta$ chosen to match
at $s_0=0.1$. Gaussian quadrature gives $\beta\simeq0.59156$.}
\label{fig:binary}
\end{figure}

\subsection{Existence of the Gaussian match}\label{sec:strict}
For a nonconstant input the posterior is equivalent to the input law
at every finite SNR because the Gaussian likelihood is strictly positive.
The minimum posterior $p$th error is therefore positive. Indeed, the
posterior has a finite $p$th moment at $s>0$ by Gaussian damping, and its
expected loss is continuous and coercive in the estimate. At $s=0$ the
same conclusion holds under our finite-risk convention. A constant
input gives the trivial match $\beta=0$.

For $s>0$ the estimator $Y_s/\sqrt{s}$ gives $M(s)\le G/s$. To prove
strictness, write $b(Y_s)=Y_s-\sqrt{s}f(Y_s)$, so that the loss is
$s^{-p/2}\norm{Z-b(Y_s)}^p$. Equality would make $b=0$ optimal.
Varying $b$ along $e_1\sin(ty_1)$, with $e_1$ the first coordinate vector,
would give, for every real $t$,
\[
 0=\E[\norm Z^{p-2} Z_1\sin(tY_{s,1})]
   =\E\cos(t\sqrt{s}X_1)\,\E[\norm Z^{p-2}Z_1\sin(tZ_1)] .
\]
The difference quotients are dominated by $p(\norm Z+1)^{p-1}$,
which justifies differentiation under the expectation, also for $p=1$ since
$\Pr(Z=0)=0$. The second equality uses independence and symmetry.
Dividing by $t$ and taking $t\to0$ gives
$0=\E[\norm Z^{p-2}Z_1^2]=\E\norm Z^p/d$, a contradiction.
Consequently $M(s)<G/s$ without a moment assumption on $X$.
Every nonconstant input with finite initial risk thus has the unique
match $\beta=1/Q_p(s_0)>0$.

\section{Which losses admit Gaussian comparison?}\label{sec:convex}

Let $\ell_0\colon\R^d\to\R$ be finite, convex and coercive, with at most
polynomial growth. Set $m=\min\ell_0$ and $\ell=\ell_0-m$. Define the
Bayes risk and the error for a Gaussian posterior of covariance $vI_d$ by
\[
 R_\ell(X,s)=\inf_f\E\ell(X-f(Y_s)),\qquad
 r(v)=\min_b\E\ell(\sqrt v Z-b),\quad v\ge0 .
\]
For $v>0$ denote the unique minimizing shift by $b_v$. For input
$\N(0,\beta I_d)$ with $\beta>0$, the optimal estimator is the conditional
mean plus $b_v$, where $v=(\beta^{-1}+s)^{-1}$. Its risk is $r(v)$.
As shown below, $r$ is a strictly increasing bijection of $[0,\infty)$.

Thus $r^{-1}(R_\ell(X,s))$ is the per-coordinate posterior variance
that gives a Gaussian error with the same Bayes risk. Define
\[
 Q_\ell(X,s)=\frac{1}{r^{-1}(R_\ell(X,s))}-s
\]
for finite risk, with value $+\infty$ at zero risk.
For $\ell(x)=\norm x^p$, we have $r(v)=(Gv)^{p/2}$ and $Q_\ell=Q_p$.
An input matches a Gaussian at $s_0$ if its risk there is
$r(\beta/(1+\beta s_0))$ for some finite $\beta\ge0$. For a positive
match, $Q_\ell(X,s_0)=1/\beta$. A decrease in $Q_\ell$ means that the
risk lies above the matched Gaussian curve at $s_1$.

\begin{theorem}\label{thm:loss}
Fix $0\le s_0<s_1<\infty$. The inequality
\[
 Q_\ell(X,s_1)\ge Q_\ell(X,s_0)
\]
holds for every input matching a Gaussian at $s_0$ if and only if
\[
 \ell_0(x)=m+(x-x_*)^{\mathsf T}A(x-x_*),
 \qquad A=A^{\mathsf T}\succ0 .
\]
For every other loss in the stated class there are counterexamples
arbitrarily close in total variation to $\N(0,I_d)$, with smooth, strongly
log-concave densities, mean zero and $\E\norm X^2=d$.
For radial losses the counterexamples can be taken rotationally
invariant with covariance $I_d$.
\end{theorem}

\begin{proof}
Write $P_t u(x)=\E u(x+\sqrt t Z)$ for Gaussian smoothing, with $P_0u=u$.
For every unit vector $e$, the distributional derivative
$\partial_{ee}\ell$ is a nonnegative measure by convexity.
If it vanished, $\ell$ would be affine on lines parallel to $e$,
contrary to coercivity. This follows first for smooth mollifications
and then for $\ell$ by local uniform convergence. Convolution with the
strictly positive Gaussian density therefore makes the Hessian of
$P_v\ell$ positive definite for every $v>0$.
By Jensen's inequality $P_v\ell(-b)\ge\ell(-b)$, so $b_v$ exists and
is unique. The implicit function theorem applied to
$\nabla P_v\ell(-b_v)=0$ and the heat equation give
\begin{equation}\label{eq:heat}
 r'(v)=\tfrac12\Delta P_v\ell(-b_v)>0,\qquad v>0 .
\end{equation}
At any minimizer $x_*$ of $\ell$ we have
$0\le r(v)\le P_v\ell(x_*)\to0=r(0)$ as $v\downarrow0$.
Convexity and coercivity give $\ell(x)\ge a\norm x-B$ for some
$a>0$ and finite $B$, by comparing secant slopes on rays from $x_*$
with their values on a sufficiently large sphere. Hence
$r(v)\ge a\sqrt v\,\E\norm Z-B$ by symmetry. This proves the claimed
range of $r$.

\smallskip
\noindent\textit{Perturbing the input law.}
Let $\gamma$ be standard Gaussian measure on $\R^d$. Perturb
$\gamma$ by a function $h\in C_c^\infty(\R^d)$ subject to the moment
constraints
\[
 \dd\mu_\epsilon=(1+\epsilon h)\dd\gamma,\qquad
 \int h(x)(1,x,\norm x^2)\dd\gamma(x)=0 .
\]
Let $X_\epsilon\sim\mu_\epsilon$ for $|\epsilon|$ small.
The constraints preserve mass, mean and total second moment. Since $h$
and its first two derivatives are bounded, the Hessian of the negative
log density is $I_d-\nabla^2\log(1+\epsilon h)\succeq I_d/2$ for small
$|\epsilon|$. At SNR $s$, set
\[
 v=(1+s)^{-1},\qquad L_s(x)=\ell(vx-b_v),\qquad K_s=P_sL_s .
\]
We claim that
\begin{equation}\label{eq:variation}
 \left.\frac{\mathrm d}{\mathrm d\epsilon}Q_\ell(X_\epsilon,s)
 \right|_{\epsilon=0}
 =-\int h(x)\frac{K_s(x)}{v^2 r'(v)}\dd\gamma(x).
\end{equation}

To see this, take $U\sim\gamma$ independent of $Z$, put
$Y=\sqrt s\,U+Z$, and define
\[
 F_\epsilon(y,a)=
 \E[(1+\epsilon h(U))\ell(U-a)\mid Y=y],\qquad
 m_\epsilon(y)=\inf_a F_\epsilon(y,a).
\]
Integrating $m_\epsilon$ under the original law of $Y$ gives
$R_\ell(X_\epsilon,s)$. Indeed, continuity in $a$ permits taking the
infimum over rational vectors and selecting the first one in an
enumeration within any prescribed positive tolerance. This argument
also applies to the conditional minima below.

For each $y$ the unperturbed posterior is $\N(\sqrt s\,v y,vI_d)$.
The unique minimizer is $a_0=\sqrt s\,v y+b_v$, with $m_0(y)=r(v)$.
Writing $q=|\epsilon|\norm h_\infty$, we have
$(1-q)F_0\le F_\epsilon\le(1+q)F_0$.
Coercivity and local uniform convergence then imply that any minimizer
$a_\epsilon$ tends to $a_0$. With
$J(y,a)=\E[h(U)\ell(U-a)\mid Y=y]$, optimality gives
\[
 \epsilon J(y,a_\epsilon)\le m_\epsilon(y)-m_0(y)
                       \le\epsilon J(y,a_0).
\]
The difference quotient converges to $J(y,a_0)$ by continuity and is
bounded by $\norm h_\infty r(v)$. Dominated convergence gives the risk
derivative $\E[h(U)\ell(U-a_0)]$. Conditional on $U=x$, the error is
$vx-\sqrt s\,vZ-b_v$, so the derivative equals $\int hK_s\dd\gamma$.
The chain rule gives \eqref{eq:variation}.

\smallskip
\noindent\textit{Removing the common Gaussian noise.}
Suppose the comparison holds for all such perturbations. At $\epsilon=0$
both values of $Q_\ell$ equal one, and the perturbed inputs still match
at $s_0$ for small $|\epsilon|$. The difference of the two values has a
minimum at zero. Put $v_i=(1+s_i)^{-1}$ and $k_i=v_i^2r'(v_i)$.
By \eqref{eq:variation},
\[
 K_{s_1}/k_1-K_{s_0}/k_0
 \in\operatorname{span}\{1,x_1,\ldots,x_d,\norm x^2\}.
\]
Indeed the functional on test functions given by integration against
this difference under $\gamma$ vanishes on the kernel of the moment
map. It factors through that finite-dimensional map. The resulting
identity holds everywhere by continuity and positivity of the Gaussian
density.

To identify the coefficient of $\norm x^2$, apply $u\mapsto\Delta P_1u(0)$.
This also works at $s_0=0$, where $K_0$ need not be differentiable.
Since $v^2(1+s)=v$, \eqref{eq:heat} gives
\[
 \Delta P_1 K_s(0)=\Delta P_{1+s}L_s(0)
 =v^2\Delta P_v\ell(-b_v)=2v^2r'(v).
\]
The functional vanishes on affine functions and takes the value $2d$
on $\norm x^2$. The difference is therefore affine. Put
$D=s_1-s_0$ and $c=k_1/k_0>0$. For some affine function $l$,
\begin{equation}\label{eq:deconvolve}
 P_D L_{s_1}=cL_{s_0}+l .
\end{equation}
In fact the two sides agree after applying $P_{s_0}$, which preserves
affine functions and is injective on tempered distributions. In Fourier
variables one can divide any compactly supported smooth test function
by the nonvanishing multiplier $\exp(-s_0\norm\xi^2/2)$.

For radial $\ell$, uniqueness and symmetry give $b_v=0$, and both
kernels are radial. Averaging any admissible $h$ over the orthogonal
group preserves the constraints and the integral in \eqref{eq:variation}.
Thus radial perturbations alone yield \eqref{eq:deconvolve}. They
preserve the full covariance because it is a scalar matrix of trace $d$.

\smallskip
\noindent\textit{Hermite expansion.}
Let $a=v_1/v_0\in(0,1)$ and $b=(b_{v_0}-b_{v_1})/v_0$, so
$L_{s_1}(x)=L_{s_0}(ax+b)$. Set
\[
 \mu=\frac{b}{1-a},\qquad
 \sigma^2=\frac{a^2D}{1-a^2},\qquad H(z)=L_{s_0}(\mu+\sigma z).
\]
Taking $\sigma>0$ in \eqref{eq:deconvolve} gives
\[
 \E H(az+\sqrt{1-a^2}Z)=cH(z)+l(\mu+\sigma z).
\]
Polynomial growth gives $H\in L^2(\gamma)$. The Gaussian averaging
operator on the left acts on the Hermite polynomials of total degree
$j$ by multiplication by $a^j$, as follows by applying it to
$\exp(t\cdot z-\norm t^2/2)$ and comparing coefficients. Its action
extends to the Hermite expansion by the $L^2$ contraction property
(Jensen's inequality and invariance of $\gamma$). Differentiating the
Gaussian kernel and using the positive definiteness of the Hessian
after smoothing gives
\[
 \int(\norm z^2-d)H(z)\dd\gamma(z)=\Delta P_1H(0)>0 .
\]
The degree-two component is nonzero. Hence $c=a^2$ and every component
of degree $j\ge3$ vanishes since $a^j\ne a^2$. By continuity $H$ agrees
everywhere with a polynomial of degree two. Undoing the affine changes
of variables and completing the square gives the stated form of
$\ell_0$, since coercivity forces the quadratic part to be positive
definite.

In particular, for any other loss the derivatives at $s_0$ and $s_1$
in \eqref{eq:variation} must differ for some admissible $h$. Choosing
the sign of $\epsilon$ makes the comparison fail strictly, and
$\mu_\epsilon\to\gamma$ in total variation.

\smallskip
\noindent\textit{Quadratic loss and an incremental observation.}
Absorb $x_*$ into the estimator. For $\ell(x)=x^{\mathsf T}Ax$,
$r(v)=v\tr A$. In addition to $Y_{s_0}$, observe $Y'=\sqrt D X+Z'$,
where $Z'$ is standard Gaussian independent of $(X,Z)$ and $D=s_1-s_0$.
The orthogonal transformation
\[
 \frac1{\sqrt{s_1}}\left(
 \sqrt{s_0}Y_{s_0}+\sqrt D Y',\
 \sqrt D Y_{s_0}-\sqrt{s_0}Y'\right)
\]
gives an AWGN output at $s_1$ and pure Gaussian noise independent of
that output and $X$. Conditioning on the pure noise shows that the
two observations have exactly the Bayes risk at $s_1$ for any loss.
In particular, ignoring $Y'$ shows that the risk is nonincreasing.

Combine an estimate $\widehat X_0$ based on $Y_{s_0}$ with $Y'/\sqrt D$
using weights $\lambda$ and $1-\lambda$. Independence and centering of
$Z'$ make the cross term zero. Taking a sequence of estimates approaching
the infimum at $s_0$, we get, with $u=R_\ell(X,s_0)/\tr A$,
\[
 \frac{R_\ell(X,s_1)}{\tr A}
 \le\min_{0\le\lambda\le1}\{\lambda^2u+(1-\lambda)^2/D\}
 =\frac{u}{1+Du}.
\]
This is the required comparison, including $u=0$.
\end{proof}

For power loss, Theorem~\ref{thm:loss} settles \eqref{eq:conjecture}
for every fixed pair of SNRs. The comparison holds for all inputs if
and only if $p=2$.

\section{The sharp slope of the reciprocal error}\label{sec:slope}

The conjectured comparison would give a lower slope of one for
$G/M(s)$. The optimal slope depends on the order of the loss and the
dimension.

\begin{theorem}\label{thm:slope}
Fix $d\ge1$ and $1\le p<\infty$. For every input and all
$0\le s_0<s_1<\infty$ with $0<M(s_0)<\infty$, set $D=s_1-s_0$. Then
\begin{equation}\label{eq:slope}
 \frac{G}{M(s_1)}-\frac{G}{M(s_0)}
 \ge\lambda_{p,d}D,\qquad
 \lambda_{p,d}=
 \begin{cases}
 0,&1\le p<2,\\
 G/(d+p-2),&p\ge2 .
 \end{cases}
\end{equation}
The constant is optimal even if $s_0>0$ is required.
\end{theorem}

\begin{proof}[Proof of the bound]
The incremental observation in Theorem~\ref{thm:loss} gives monotonicity
for every $p$, proving the bound for $p<2$. For $p\ge2$, let $W$ be
independent of $Z$, with finite $p$th moment. Put
$B(t)=\E\norm{W+\sqrt t Z}^p$. Since
$\Delta\norm{x}^p=p(d+p-2)\norm x^{p-2}$ (with the last factor one
when $p=2$), the heat equation and H\"older's inequality give, for $t>0$,
\[
 \frac{\mathrm d}{\mathrm dt}B(t)^{2/p}
 =(d+p-2)B(t)^{2/p-1}\E\norm{W+\sqrt t Z}^{p-2}
 \le d+p-2.
\]
The Gaussian convolution and its time derivative on compact subintervals
of $t>0$ are bounded by a constant times $1+\norm W^p$ conditional on
$W$. Continuity at zero follows from $L^p$ convergence. Integrating and
using $W=\lambda(X-\widehat X_0)$, $t=(1-\lambda)^2/D$ with the fresh
noise $-Z'$ and $D=s_1-s_0$, we obtain
\[
 \begin{aligned}
 M(s_1)&\le\min_{0\le\lambda\le1}
 \left\{\lambda^2M(s_0)+(d+p-2)\frac{(1-\lambda)^2}{D}\right\}\\
 &=\left(\frac1{M(s_0)}+\frac{D}{d+p-2}\right)^{-1}.
 \end{aligned}
\]
Here we again let the initial risk tend to its infimum. Taking
reciprocals proves \eqref{eq:slope}.
\end{proof}

To test sharpness we compute the initial slope for finite constellations.
Let $U$ be uniform on the $2d$ points $\{\pm e_j\}_{j=1}^d$, and let
$T\ge0$ be independent of $U$ with finite support. Write $X=TU$ and
$r_p=\E T^p>0$. By symmetry and convexity $R_p(X,0)=r_p$.

\begin{lemma}\label{lem:low}
If $p\ge2$ and $T>0$ almost surely, let $a_p=\E T^{p-2}$. Then
\begin{equation}\label{eq:low}
 \begin{aligned}
 R_p(X,s)&=r_p-\frac{p r_p^2}{2(d+p-2)a_p}s+o(s),\\
 Q'_p(0+)&=\frac{G r_p^{1-2/p}}{(d+p-2)a_p}-1 .
 \end{aligned}
\end{equation}
If $1\le p<2$ and $\Pr(T=0)>0$, then $R_p(X,s)=r_p+o(s)$ and
$Q'_p(0+)=-1$.
\end{lemma}

\begin{proof}
For $u=\sqrt s\,y$ define the unnormalized posterior risk
\[
 F(u,s,z)=\E\!\left[e^{u\cdot X-s\norm X^2/2}\norm{X-z}^p\right].
\]
Projection onto the ball of radius $B=\max T$ cannot increase the
loss. Thus $R_p(X,s)=\int\min_{\norm z\le B}F(\sqrt s\,y,s,z)\dd\gamma(y)$.
The integral with $z=0$ is $r_p$. Denote the pointwise gain over this
estimate by $J(u,s)=F(u,s,0)-\min_z F(u,s,z)$.

Suppose first that $p\ge2$ and $T>0$. The finite support is separated
from zero, so $F$ is smooth near $(0,0,0)$. Symmetry and
$\E UU^{\mathsf T}=I_d/d$ give
\[
 \nabla_z F(u,s,0)=-\frac{p r_p}{d}u+o(\norm u),\qquad
 \nabla_z^2 F(0,0,0)=\frac{p(d+p-2)a_p}{d}I_d .
\]
The first expansion holds jointly as $(u,s)\to(0,0)$ because
$\nabla_z F(0,s,0)=0$ for every $s$. The implicit function theorem and
strict convexity give the unique minimizer
\[
 z_*(u,s)=\frac{r_p}{(d+p-2)a_p}u+o(\norm u).
\]
Taylor expansion about $z=0$ now gives
\[
 J(u,s)=\frac{p r_p^2}{2d(d+p-2)a_p}\norm u^2+o(\norm u^2).
\]
On $\norm y\le s^{-1/4}$ the remainder is uniformly
$o(1)s\norm y^2$. Outside this ball,
$0\le J(\sqrt s\,y,s)\le r_p e^{B\sqrt s\norm y}$, whose tail integral
is $o(s)$ by Cauchy--Schwarz and the Gaussian tail bound. Integrating
and using $\E\norm Z^2=d$ gives the first line of \eqref{eq:low}.
Differentiating $G R_p(X,s)^{-2/p}-s$ at zero gives the second.

Now suppose $1\le p<2$ and $w=\Pr(T=0)>0$. The atom at zero contributes
$w\norm z^p$. For the remaining terms use the supporting hyperplane
at $z=0$. Their combined gradient there is $O(\norm u)$ uniformly
for small $s$ by symmetry and finite support. Hence for small $u,s$,
\[
 0\le J(u,s)\le
 \sup_{\norm z\le B}\{C\norm u\norm z-w\norm z^p\}.
\]
For $p=1$ this is zero when $C\norm u\le w$. For $1<p<2$ the bound is
$O(\norm u^{p/(p-1)})$, where $p/(p-1)>2$. The same truncation gives
an integrated gain of $o(s)$ in both cases.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:slope}]
Take $T=1$ for $p\ge2$ and $T$ uniform on $\{0,1\}$ for $1\le p<2$.
By Lemma~\ref{lem:low} the right derivative of $G/M(s)=Q_p(s)+s$ at
zero equals $\lambda_{p,d}$. The secant slope between $s$ and $2s$
has the same limit as $s\downarrow0$.
For $p>2$, Gaussian radial integration and strict moment monotonicity give
\[
 \E\norm Z^p=(d+p-2)\E\norm Z^{p-2}
 <(d+p-2)(\E\norm Z^p)^{(p-2)/p}.
\]
Hence $G<d+p-2$ for $p>2$. Together with the zero slope for $p<2$,
this gives $\lambda_{p,d}<1$ for every $p\ne2$.
\end{proof}

\section{Infinitely many crossings with one Gaussian curve}\label{sec:cross}

\begin{theorem}\label{thm:cross}
Fix $d\ge1$ and $1\le p<\infty$ with $p\ne2$. There exist a symmetric
input $X$ and a fixed $\beta>0$ such that $M_p(X,s)-G\beta/(1+\beta s)$
alternates strictly in sign along a sequence $s_j\downarrow0$ of
positive SNRs. One can require $\E\norm X^q<\infty$ for all $0<q<p+2$.
For every positive integer $n$, a finite constellation can produce
at least $n$ sign changes.
\end{theorem}

\begin{proof}
An input is symmetric if $X\stackrel{\mathrm{law}}{=}-X$.
For a symmetric input with $0<\E\norm X^p<\infty$, put
$H_X(s)=Q_p(X,s)-Q_p(X,0)$. The matched Gaussian at zero has
$\beta=M_p(X,0)/G$, and the difference in the theorem has sign opposite
to $H_X(s)$. Start with the constellation $X=TU$ used for sharpness
in Theorem~\ref{thm:slope}. Then $Q'_p(0+)<0$, so we may choose
$\sigma_0>0$ with $H_X(\sigma_0)<0$.

\smallskip
\noindent\textit{Adding rare symbols.}
Fix a current finite constellation of this form with $Q'_p(0+)<0$.
For sufficiently small $\tau>0$ set $L=\log(1/\tau)$, using the natural logarithm,
and take $A=L/\sqrt\tau$ and $w=\tau L/A^p$. Replace the input law
$\mu_X$ by the mixture
\[
 \mu_{\mathrm{new}}=(1-w)\mu_X+w\,\mathcal L(AU),
\]
where $\mathcal L(AU)$ denotes the law of $AU$. Write $R_{\mathrm{new}}$ and $H_{\mathrm{new}}$ for the
functions under the new law. By symmetry, with $r_p=\E\norm X^p$,
\[
 R_{\mathrm{new}}(0)=(1-w)r_p+wA^p=r_p+\tau L+o(\tau),
\]
since $w=o(\tau)$. For $p>2$ both moments in \eqref{eq:low} converge
to their old values because $wA^p\to0$ and $wA^{p-2}\to0$. For $p<2$
the atom at zero persists. Thus the new input still has negative
initial $Q_p$ slope when $\tau$ is small enough.

At $s=\tau$, use a near-optimal estimate for the old constellation
if $\norm{Y_\tau}<L/2$. Project this estimate onto the old support
ball of radius $B$. Otherwise decode to the nearest point of
$\{\pm L e_j\}_{j=1}^d$ and divide by $\sqrt\tau$.
Choose $\tau$ so that $B<A$ and
$\sqrt\tau B<L/6$. On $\norm Z<L/3$ the threshold separates the two
constellations and nearest-neighbor decoding of a new symbol is exact,
since the new output means are at least $\sqrt2 L$ apart. All errors
have norm at most $2A$. Restricting the risk to the old component
for the lower bound and taking the infimum over the old estimators
for the upper bound gives
\[
 (1-w)R_p(X,\tau)\le R_{\mathrm{new}}(\tau)
 \le(1-w)R_p(X,\tau)+(2A)^p\Pr(\norm Z\ge L/3).
\]
The last term is $o(\tau)$ because $A^p=L^pe^{pL/2}$ and the Gaussian
tail decays as $O(e^{-cL^2})$ for some $c>0$. Lemma~\ref{lem:low} now
gives $R_{\mathrm{new}}(\tau)=r_p+O(\tau)$. Expanding $u\mapsto Gu^{-2/p}$
at $r_p$ yields
\[
 H_{\mathrm{new}}(\tau)=\frac{2G}{p}r_p^{-2/p-1}\tau L+o(\tau L)>0.
\]
The negative initial slope gives $H_{\mathrm{new}}(\sigma)<0$ for some
$0<\sigma<\tau$.

\smallskip
\noindent\textit{Continuity of the risk.}
We need convergence under a change of input law at fixed SNR and
continuity in SNR for a fixed input. For $s>0$, the substitution in
Section~\ref{sec:strict} gives
\begin{equation}\label{eq:noise}
 R_p(X,s)=s^{-p/2}\inf_b\E\norm{Z-b(Y_s)}^p .
\end{equation}
Restricting $b$ to the ball of radius $B$ increases the inner infimum by
at most
\[
 T_B=2^p\E[\norm Z^p\ind_{\{\norm Z>B\}}].
\]
Indeed, projection cannot increase the loss when $\norm Z\le B$, and
otherwise the new loss is at most $(2\norm Z)^p$. The resulting increase
in $R_p$ is at most $s^{-p/2}T_B$. For bounded $b$ the inner conditional
risk given $X=x$ is uniformly bounded by $\E(\norm Z+B)^p$.
Total variation convergence of input laws thus gives uniform convergence
of the restricted objectives, hence convergence of their infima.
Letting $B\to\infty$ proves continuity in total variation for fixed $s>0$.

For an arbitrary fixed input, the inner infimum in \eqref{eq:noise}
is continuous for $s>0$. Indeed, the conditional risk of a bounded
noise estimate is $g_b(\sqrt s\,x)$, where $g_b$ in
Section~\ref{sec:grid} is bounded by $H_B$ and Lipschitz with constant
$K_B$ uniformly in $b$. Its change from $s$ to $t$ is bounded by
$\min\{2H_B,K_B|\sqrt s-\sqrt t|\,\norm x\}$. Dominated convergence
and then $B\to\infty$ give continuity without moment assumptions.

To include $s=0$ for inputs with finite $p$th moment, projecting the
signal estimate $f$ costs at most
$2^p\E[\norm X^p\ind_{\{\norm X>B\}}]$, uniformly for $s\ge0$.
Let $\varphi_d$ denote the standard Gaussian density. For
$\norm{f(y)}\le B$ the absolute difference in risks at $s,t\ge0$ is
bounded by
\[
 \E\!\left[(\norm X+B)^p
 \norm{\varphi_d(\cdot-\sqrt s\,X)-\varphi_d(\cdot-\sqrt t\,X)}_{L^1}\right].
\]
This tends to zero as $t\to s$ by continuity of translations in $L^1$
and dominated convergence. Taking infima and removing the bound on $f$
proves continuity in SNR, including at zero.

\smallskip
\noindent\textit{Preserving the signs in the limit.}
At each fixed positive SNR the new risk converges to the old one as
$\tau\downarrow0$, since the total variation distance is at most $w$.
The zero-SNR risks also converge. Consequently, any finite list of
strict signs of $H_X$ persists for sufficiently small $\tau$.
At stage $j\ge1$ choose
\[
 0<\sigma_j<\tau_j<\min(\sigma_{j-1},e^{-j}),\qquad
 H_j(\sigma_j)<0<H_j(\tau_j),
\]
where $H_j$ corresponds to the law $\mu_j$ after the update.
Stopping after finitely many stages proves the finite assertion.
For the infinite construction, record the margin $\eta(t)=|H_i(t)|$
when a point $t$ first appears at stage $i$, including $\sigma_0$.
Require at each later stage $j$ that
$|H_j(t)-H_{j-1}(t)|<2^{-j-1}\eta(t)$ for all earlier points.
There are only finitely many constraints at each stage.

With $L_j,A_j,w_j$ as above, $\sum_j w_j<\infty$, so the laws converge
in total variation to the symmetric probability measure
\[
 \mu_\infty=\left(\prod_{i\ge1}(1-w_i)\right)\mu_0+
 \sum_{j\ge1}w_j\left(\prod_{i>j}(1-w_i)\right)\mathcal L(A_jU).
\]
The original component has positive weight. For $0<q<p+2$,
\[
 w_j A_j^q
 =\tau_j^{1-(q-p)/2}L_j^{1+q-p}
\]
is summable since $L_j>j$ and the power of $\tau_j$ is positive.
Dominated convergence in the mixture therefore gives convergence of
the $q$th moments. Taking $q=p$ and using symmetry gives convergence
of the risks at zero.

Let $X_\infty\sim\mu_\infty$. By the two convergence statements,
$H_j(t)\to H_{X_\infty}(t)$ at each recorded point. The total change
after its creation is at most $\eta(t)/2$. Thus all signs persist for
the single choice $\beta=M_p(X_\infty,0)/G>0$. Continuity gives a zero
between each consecutive pair of opposite signs.
\end{proof}

\section{The optimal multiplicative constant}\label{sec:constant}

Let $C_{p,d}$ be the smallest factor multiplying the right-hand side
of \eqref{eq:conjecture} for which the implication holds in dimension
$d$. Equivalently, it is the supremum of
\[
 M(s_1)\left(\frac{1}{M(s_0)}+\frac{s_1-s_0}{G}\right)
\]
over all inputs and $0\le s_0<s_1$ with $0<M(s_0)<\infty$, by
Section~\ref{sec:strict}. Set $C_p=\sup_{d\ge1} C_{p,d}$.
For $W\in\R^d$ write $A(W)=(\E\norm W^p)^{2/p}$. At unit SNR we have the representation
\begin{equation}\label{eq:variational}
 C_{p,d}=
 \sup_{\substack{W\,\stackrel{\mathrm{law}}{=}\,-W\\0<A(W)<\infty}}
 M_p(W,1)\left(\frac1{A(W)}+\frac1G\right).
\end{equation}

Indeed, given an initial estimate $\widehat X_0$ of finite risk, put
$D=s_1-s_0$ and $W=\sqrt D(X-\widehat X_0)$. The additional observation
in Theorem~\ref{thm:loss} gives $Y'-\sqrt D\widehat X_0=W+Z'$ with
$Z'$ independent of $W$. Using the estimate
$\widehat X_0+D^{-1/2}f(W+Z')$ and taking the infimum over $f$ yields
$M(s_1)\le M_p(W,1)/D$. Replacing the law of $W$ by its equal mixture
with the law of $-W$ preserves $A(W)$ and cannot decrease $M_p(W,1)$.
In fact $R_p$ is reflection invariant and concave in the input law as
an infimum of linear functionals, and $u\mapsto u^{2/p}$ is increasing.
If $S$ denotes the supremum on the right of \eqref{eq:variational},
then $D M(s_1)(1/A(W)+1/G)\le S$. Letting the initial risk tend to its
infimum gives $A(W)\to D M(s_0)$ and proves $C_{p,d}\le S$. Conversely, take
$X=W$ symmetric and $s_0=0$, $s_1=1$. The zero estimator is optimal
at zero SNR, so $M(0)=A(W)$. If a positive initial SNR is required,
let $s_0\downarrow0$ with $s_1=1$ and use the continuity proved in
Section~\ref{sec:cross}.

\begin{theorem}\label{thm:constant}
For $p=2$ we have $C_{2,d}=C_2=1$. For every fixed
$p\in[1,\infty)\setminus\{2\}$,
\[
 1<C_{p,d}<2,\qquad
 \lim_{d\to\infty}C_{p,d}=1,\qquad
 1<C_p=\max_{d\ge1}C_{p,d}<2 .
\]
The supremum in \eqref{eq:variational} is attained for every $p,d$.
Moreover, $\displaystyle\lim_{p\to\infty} C_p=e^{1/e}$.
\end{theorem}

\begin{proof}
Write $A=A(W)$ and $F_{p,d}(W)=M_p(W,1)(1/A+1/G)$. Gaussian inputs
give equality in \eqref{eq:conjecture}. Thus Theorem~\ref{thm:loss}
proves the assertion for $p=2$ and gives $C_{p,d}>1$ for $p\ne2$.
The estimators $0$ and $W+Z$ yield
\[
 M_p(W,1)\le\min(A,G),\qquad
 F_{p,d}(W)\le1+\min(A/G,G/A).
\]

\smallskip
\noindent\textit{Attainment in fixed dimension.}
For $p\ne2$, along any maximizing sequence the $A$'s eventually lie
in a compact subinterval of $(0,\infty)$. The laws are tight by
Markov's inequality. Pass to a subsequence converging weakly to a
symmetric law, say that of $W_*$, with $A\to A_*>0$.
Lower semicontinuity gives $A(W_*)\le A_*$.

In \eqref{eq:noise} at $s=1$ we can restrict the infimum to bounded
continuous $b$. First truncate, then use density of bounded continuous
functions in $L^p$ of the output law and the triangle inequality.
For each such $b$, $w\mapsto\E\norm{Z-b(w+Z)}^p$ is bounded and
continuous by dominated convergence. Hence $M_p(W,1)$ is upper
semicontinuous in the input law. It follows that
\[
 1<C_{p,d}\le M_p(W_*,1)(1/A_*+1/G).
\]
In particular $W_*$ is not concentrated at zero, and replacing $A_*$
by $A(W_*)$ can only increase the right side. This proves attainment.
Equality $F_{p,d}(W_*)=2$ would require $A(W_*)=G$ and
$M_p(W_*,1)=G$, contrary to the strict bound of Section~\ref{sec:strict}.

\smallskip
\noindent\textit{Increasing dimension at fixed order.}
For a random vector $V$ write $\Lp{V}{q}=(\E\norm V^q)^{1/q}$. Take an
integer $k\ge1$ with $2k\ge p$, let $N\sim\N(0,1)$ and set
\[
 B_p=k^{1+1/(2k)}\Lp{N^2-1}{2k}+2\Lp{N}{2k}.
\]
Given $W=x$, put $u=\norm x$ and $t=\sqrt{d+u^2}$. Uniformly in $x$,
\[
 \big|\,\norm{x+Z}-t\,\big|
 \le\frac{|\norm Z^2-d|+2|x\cdot Z|}{t},\qquad
 \Lp{\norm{x+Z}-t}{p}\le B_p .
\]
To verify the second inequality, expand the $2k$th moment of
$\sum_{i=1}^d(Z_i^2-1)$. Each index in a nonzero term occurs at least
twice, so there are at most $\sum_{j=1}^k d^j j^{2k}\le k d^k k^{2k}$
such terms. H\"older's inequality bounds each in absolute value by
$\E|N^2-1|^{2k}$. Also $x\cdot Z$ has the law of $uN$.
In particular, $|\sqrt G-\sqrt d|\le B_p$ by taking $x=0$.

For $Y=W+Z$, consider the estimator $a(Y)Y$, where
$a(y)=(1-d/\norm y^2)_+$ and $a(0)=0$. Compare it with the coefficient
$a_0=u^2/t^2$, which depends on the unobserved input norm.
Writing $r=\norm Y$, we have
\[
 \norm{(a(Y)-a_0)Y}\le2|r-t|.
\]
For $r\ge\sqrt d$ the left side equals
$|r-t|(d/t^2+d/(rt))$. For $r<\sqrt d$ it is
$a_0r\le2(t-\sqrt d)\le2(t-r)$.
For $u>0$, factor $a_0$ out of $(1-a_0)x-a_0Z$ and apply the
preceding norm estimate with $x$ replaced by $(1-a_0)x/a_0$. This gives
\[
 \Lp{(1-a_0)x-a_0Z}{p}
 \le \sqrt{(1-a_0)^2u^2+a_0^2d}+B_p
 =\sqrt{\frac{du^2}{d+u^2}}+B_p ,
\]
also valid at $u=0$. By the triangle inequality, the conditional $L^p$ error of
$a(Y)Y$ is at most $\sqrt{du^2/(d+u^2)}+3B_p$. The function
$w\mapsto w(1+w^{2/p}/d)^{-p/2}$ is concave on $[0,\infty)$ since
its derivative is $(1+w^{2/p}/d)^{-1-p/2}$. Taking the outer $L^p$
norm, then using Minkowski's inequality and Jensen's inequality with
$w=\norm W^p$, gives
\[
 \sqrt{M_p(W,1)}\le\sqrt{\frac{dA}{d+A}}+3B_p .
\]
If $A/G$ stays in a compact subinterval of $(0,\infty)$, then
$G/d\to1$ and this estimate gives $F_{p,d}(W)\le1+o(1)$ uniformly
there. If $A/G$ tends to zero or infinity the elementary bound at the
start of the proof suffices. Taking subsequences of maximizing inputs
proves $C_{p,d}\to1$. For $p\ne2$, since $C_{p,1}>1$, the maximum over
dimensions is attained at a finite $d$ and is strictly less than two.

\smallskip
\noindent\textit{A dimension-free upper bound as $p\to\infty$.}
Assume $p\ge2$ and put $g_p=(\E|N|^p)^{2/p}$. Use the linear estimator
$(1-\lambda)(W+Z)$ with $0\le\lambda\le1$. Let $\theta$ be uniform on
the unit sphere and independent of $(W,Z)$. Rotational invariance gives
$\E_\theta|\theta\cdot x|^p=\kappa_{p,d}\norm x^p$. Taking $x=Z$ and
averaging gives $\kappa_{p,d}=(g_p/G)^{p/2}$. In particular,
\[
 \E|\theta\cdot W|^p=(g_p A/G)^{p/2},
\]
and $\theta\cdot Z$ is standard normal independent of $(\theta,W)$.

For $b\ge0$, the function $f_b(x)=\E|x^{1/p}+bN|^p$ is concave on
$[0,\infty)$. For $x>0$ its derivative is
$\E\psi(1+bN/x^{1/p})$, with $\psi(t)=t|t|^{p-2}$.
Differentiation is justified on compact positive intervals by Gaussian
moments. The paired sum $\psi(1+t)+\psi(1-t)$ is nondecreasing for
$t\ge0$ since $|1+t|\ge|1-t|$ and
$\psi'(u)=(p-1)|u|^{p-2}$ for $p>2$ (for $p=2$ the sum is constant).
Pairing $N$ with $-N$ shows $f_b'$ is nonincreasing, and continuity at
zero gives the claim.

Apply the projection identity to the estimation error. Symmetry of
the projected noise and Jensen's inequality give
\[
 (g_p/G)^{p/2}\E\norm{\lambda W-(1-\lambda)Z}^p
 =\E f_{1-\lambda}(|\lambda\theta\cdot W|^p)
 \le f_{1-\lambda}\big(\lambda^p(g_p A/G)^{p/2}\big).
\]
Writing $a\sqrt p=\sqrt{g_p A/G}$ yields
\begin{equation}\label{eq:scalar}
 F_{p,d}(W)
 \le\left(\frac1{a^2p}+\frac1{g_p}\right)
 \left(\E|\lambda a\sqrt p+(1-\lambda)N|^p\right)^{2/p}.
\end{equation}

Stirling's formula applied to
$\E|N|^p=2^{p/2}\Gamma((p+1)/2)/\sqrt\pi$ gives $g_p/p\to1/e$.
Consider any sequence $p\to\infty$, allowing both $W$ and $d$ to vary.
Pass to a subsequence along which $a$ has a limit in $[0,\infty]$.
If $a\to0$ or $a\to\infty$, then $A/G=a^2p/g_p$ has the same limit,
and $\limsup F_{p,d}(W)\le1$. Otherwise let $a\to a_0\in(0,\infty)$.
For fixed $\lambda$, the substitution $N=\sqrt p\,z$ gives
\[
 \begin{aligned}
 &\lim_{p\to\infty}\frac1p
   \left(\E|\lambda a\sqrt p+(1-\lambda)N|^p\right)^{2/p}\\
 &\hspace{22mm}=\sup_{z\ge0}
      \big(\lambda a_0+(1-\lambda)z\big)^2 e^{-z^2}.
 \end{aligned}
\]
Indeed, before taking the limit we have the squared Lebesgue $L^p$
norm of $|\lambda a+(1-\lambda)z|e^{-z^2/2}$ times $(p/(2\pi))^{1/p}$.
Replacing $a$ by $a_0$ changes the norm by at most
$\lambda|a-a_0|\norm{e^{-z^2/2}}_{L^p(\R)}$, which tends to zero. The fixed
function is bounded, continuous and integrable, so its $L^p$ norms
tend to its supremum. Negative $z$ give no larger value than $|z|$.

For $0<a_0\le1$, choose $\lambda=1-a_0^2$. Differentiating in $z$
gives the maximum at $z=a_0$. For $a_0\ge1$, choose $\lambda=0$, so
the maximum occurs at $z=1$. Thus \eqref{eq:scalar} gives
\[
 \limsup F_{p,d}(W)\le
 \begin{cases}
 (1+e a_0^2)e^{-a_0^2},&0<a_0\le1,\\
 1+1/(e a_0^2),&a_0\ge1 .
 \end{cases}
\]
The maximum is $e^{1/e}$ at $a_0^2=1-1/e$. Applying this argument to
maximizers along a sequence realizing the upper limit of $C_p$ gives
$\limsup_{p\to\infty} C_p\le e^{1/e}$.

\smallskip
\noindent\textit{A matching binary input.}
Let $d=1$ and $W$ be equiprobable on $\{-b,b\}$ with
$b^2=p(1-1/e)$. For $p>1$, the stationarity equation for the posterior
loss is $e^{by}(b-a)^{p-1}=e^{-by}(b+a)^{p-1}$ on $-b<a<b$.
The minimizing estimate is $b\tanh(by/(p-1))$, whence
\[
 R_p(W,1)=b^p e^{-b^2/2}
 \E\!\left[\cosh\!\left(\frac{bN}{p-1}\right)^{1-p}\right].
\]
The integrand is bounded by one and converges pointwise to
$\exp(-(1-1/e)N^2/2)$ by the expansion of $\log\cosh$ at zero.
The expectation has a positive limit, so its $2/p$ power tends to one.
Using $A=b^2$ and $G=g_p$ in \eqref{eq:variational}, we obtain
\[
 \liminf_{p\to\infty}C_p\ge
 \lim_{p\to\infty}(1+b^2/g_p)e^{-b^2/p}=e^{1/e}.\qedhere
\]
\end{proof}

\section{Approximation by a finite search}\label{sec:finite}

For $1\le p<\infty$ and $0<\epsilon<1$ we construct a lower bound
$\underline C$ with $C_p-\epsilon\le\underline C\le C_p$.
Use $\eta=\epsilon/2$ for reducing the problem to a finite set and
the remaining $\eta$ for evaluating its elements. For a numerical
algorithm we take $\epsilon$ rational and assume $p$ can be supplied
to arbitrary precision.

\subsection{Dimension cutoff}
By the elementary bound in Theorem~\ref{thm:constant}, inputs outside
$\eta G\le A\le G/\eta$ give $F_{p,d}(W)\le1+\eta$.
For $d\ge4B_p^2$, the estimates in that proof give $\sqrt G\ge\sqrt d/2$
and, on the indicated interval,
\[
 \begin{aligned}
 \sqrt{F_{p,d}(W)}
 &\le \sqrt{\frac{1/A+1/G}{1/A+1/d}}
       +3B_p\sqrt{1/A+1/G}\\
 &\le \max(1,\sqrt{d/G})+\frac{6\sqrt2 B_p}{\sqrt{\eta d}}
 \le 1+\frac{11B_p}{\sqrt{\eta d}} .
 \end{aligned}
\]
Here $\sqrt{d/G}\le(1-B_p/\sqrt d)^{-1}\le1+2B_p/\sqrt d$.
Thus all $d\ge (44B_p)^2\eta^{-3}$ give at most
$(1+\eta/4)^2\le1+\eta$. We retain all dimensions up to an integer
upper bound for this cutoff.

\subsection{Discretizing the input law}\label{sec:grid}
Fix a remaining dimension and use \eqref{eq:noise} at $s=1$. For
$\norm{b(y)}\le B$ define
\[
 g_b(w)=\int_{\R^d}\norm{y-w-b(y)}^p\varphi_d(y-w)\dd y .
\]
The functions $g_b$ take values in $[0,H_B]$ and have a common
Lipschitz constant $K_B$, where
\[
 \begin{aligned}
 H_B&=\E(\norm Z+B)^p,\\
 K_B&=\E\big[p(\norm Z+B)^{p-1}+\norm Z(\norm Z+B)^p\big].
 \end{aligned}
\]
For fixed $y$, integrate the change in the integrand along a line
segment in $w$. The integrand is absolutely continuous along the segment,
including when $p=1$. Bounding its directional derivative almost
everywhere and using $\nabla\varphi_d(z)=-z\varphi_d(z)$ gives $K_B$
after integration in $y$.

Move the mass of $\{\norm W>L\}$ to zero. Round each remaining coordinate
toward zero to a multiple of $h>0$. On the resulting grid of $J$ points
in the ball of radius $L$, round each nonzero point mass down to a
multiple of $1/n$, with $n$ a positive integer. Put the remaining mass
at zero. Opposite points receive equal masses. The new input $W'$ is
symmetric and $A'=A(W')\le A$. Using Markov's inequality, the uniform
bounds on $g_b$, and the cost of restricting $b$, we have
\[
 \begin{aligned}
 |R_p(W,1)-R_p(W',1)|
 &\le T_B+H_B\frac{(G/\eta)^{p/2}}{L^p}
      +K_B\sqrt d\,h+H_B J/n .
 \end{aligned}
\]
Only one $T_B$ occurs because both increases due to restriction belong
to $[0,T_B]$. The other terms bound the changes due to moving the tail
mass, rounding the locations and rounding the masses, respectively.

Both risks belong to $[0,G^{p/2}]$. On that interval a modulus of
continuity for $u\mapsto u^{2/p}$ is
\[
 \omega(t)=t^{2/p}+(2/p)G^{1-p/2}t .
\]
The first term suffices for $p\ge2$ by subadditivity, and the second
for $p\le2$ by the mean value theorem. Choose $B,L$ large, then $h$
small and finally $n$ large, so that $\omega$ of the error bound is at
most $\eta^2G/2$. These choices can be made with rational $B,L,h$.
For instance $T_B\le2^p\E\norm Z^{p+2}/B^2$, and upper bounds for
$H_B,K_B$ follow by splitting the integrands at $\norm Z=1$ and
using Gaussian moments
$\E\norm Z^q=2^{q/2}\Gamma((d+q)/2)/\Gamma(d/2)$ for $q\ge0$.

Since $1/A+1/G\le2/(\eta G)$, the loss in the objective at the old
multiplier is at most $\eta$. Replacing $A$ in that multiplier by
$A'>0$ can only increase the objective. If $A'=0$, the original
objective is at most $\eta$. Consequently the maximum $V$ of one
and the exact objectives of all symmetric nonzero grid laws with
masses in multiples of $1/n$, over the retained dimensions, satisfies
\[
 C_p-\eta\le V\le C_p .
\]

\subsection{Evaluating the finite set}
For each candidate with $A'>0$, at least $1/n$ of the mass lies at
distance at least $h$ from zero. Thus $A'\ge h^2n^{-2/p}$ and
$1/A'+1/G\le n^{2/p}/h^2+1/G$.
Write its support and probabilities as $w_i,\pi_i$. By projecting the
signal estimator onto the ball of radius $L$, we obtain
\[
 R_p(W',1)=\int_{\R^d}\min_{\norm a\le L}
   \sum_i\pi_i\norm{w_i-a}^p\varphi_d(y-w_i)\dd y .
\]
Restrict $y$ to $[-U,U]^d$ for $U>L$, and set $c_d=(2\pi)^{-d/2}$.
On this domain the sum is Lipschitz in $a$ and $y$ with respective
constants
\[
 L_a=c_d p(2L)^{p-1},\qquad L_y=c_d e^{-1/2}(2L)^p ,
\]
since $\sup_z\norm{\nabla\varphi_d(z)}=c_d e^{-1/2}$.
Taking a minimum in $a$ preserves the bound in $y$.
Partition the cube into cells of diameter at most $\delta$ and at one
point of each cell minimize over a finite $\rho$-net of the action ball.
The volume-weighted sum differs from the risk by at most
\[
 (2L)^p\Pr(\norm Z>U-L)+(2U)^d(L_a\rho+L_y\delta).
\]
Indeed, outside the cube the error norm is at most $2L$ and
$\norm Z>U-L$. Inside, the two Lipschitz bounds control the errors
in minimization and integration. A coordinate grid rounded toward
zero with mesh at most $\rho/\sqrt d$ supplies the required net.

First increase $U$ using $\Pr(\norm Z>U-L)\le d/(U-L)^2$, then decrease
$\rho,\delta$. Enclose the finite sums by interval arithmetic and
intersect each risk interval with $[0,G^{p/2}]$. By the modulus $\omega$
and the bound on $1/A'+1/G$, refining the grids and arithmetic precision
gives an interval of width at most $\eta$ for every objective, including
the errors in evaluating $G$ and $A'$. Taking the maximum of one and
all lower endpoints yields $\underline C$ with
$C_p-\epsilon\le V-\eta\le\underline C\le C_p$.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof. The authors revised and formalized it.
Codex assisted with checking the calculations, translating
and editing the manuscript, and preparing the \LaTeX{} source.

\end{document}